%% file: fivefold-hodge-frontier.tex
\documentclass[11pt]{article}
\input{mathlake-preamble}

\title{Signed Mukai diagonals and derived equivalences of fivefolds}
\date{September 2026}
\hypersetup{pdftitle={Signed Mukai diagonals and derived equivalences of fivefolds}}

\begin{document}
\maketitle

\begin{abstract}
    \noindent For every Hochschild diagonal of a smooth projective complex variety, a
Fourier--Mukai equivalence preserves both the ordinary Hodge-number sum and
the sum signed by the parity of the antiholomorphic degree.  The latter is
the signature of a Hermitian form obtained from the generalized Mukai
pairing.  In dimension five these invariants determine $h^{0,3}$ and
$h^{1,4}$ and reduce the unrestricted Hodge-number problem to two numerical
parameters, one of which is the possible failure of invariance of
$h^{0,2}$.  Albanese methods remove this structure-sheaf ambiguity when the
Albanese image has dimension at least three.  The general fivefold case
remains open, while a theorem of Abuaf proves invariance of all Hodge numbers
for fivefolds with trivial canonical bundle.
\end{abstract}

\section{Introduction}

The conjecture that derived-equivalent smooth projective complex varieties
have the same Hodge numbers is known in dimensions at most three.  For
fourfolds, the topological signature is a derived invariant and, together
with the Hochschild--Kostant--Rosenberg decomposition and the known edge
invariants, determines the full Hodge diamond
\cite{hexagon:2609.00104v1}.  The next unresolved case is dimension five.
The purpose of this paper is to isolate the extra information contained in
the signed Hochschild diagonals and to identify exactly what they leave
undetermined.

There is a complete result under a natural geometric hypothesis.  Abuaf
proved that derived-equivalent smooth projective complex fivefolds with
$K_X\simeq\cO_X$ have the same Hodge numbers \cite{Abuaf2026}; triviality of
$K_Y$ follows from compatibility with the Serre functor.  His proof refines
the Mukai pairing on the individual odd Hochschild diagonals.  After
composition with complex conjugation, the resulting Hermitian forms are
preserved by Fourier--Mukai equivalences, and their signatures are computed
using Lefschetz decomposition and the Hodge--Riemann bilinear relations.  A
fivefold Riemann--Roch identity at $c_1=0$,
\[
 \chi(X,\Omega_X^2)=-11\chi(X,\Omega_X^1),
\]
then separates the remaining terms \cite{HauptLukasStelle2009}.  Thus the
two numerical ambiguities found below both vanish when the canonical bundle
is trivial.  For unrestricted fivefolds they remain open.

There is also a complementary reduction governed by the Albanese map.  The
results of Caucci--Pareschi, Mammola, and Popa--Schnell imply that all
$h^{0,q}$ are invariant as soon as the Albanese image has dimension at least
three.  Section~\ref{sec:albanese} gives the precise stable/non-stable
argument and describes the residual higher-direct-image defects when the
Albanese image has dimension two or one.

Figure~\ref{fig:hodge-diamond} records the resulting division of labor among
the available invariance statements.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=.86cm,y=.68cm,
  hdcell/.style={draw=black!60,rounded corners=1.2pt,minimum width=1.12cm,
    minimum height=.46cm,inner sep=1.5pt,font=\scriptsize}
]
  \foreach \p/\q in {0/0,5/5}
    \node[hdcell,fill=hdconstant] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
  \foreach \p/\q in {0/5,5/0,0/4,4/0,1/5,5/1}
    \node[hdcell,fill=hdhkr] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
  \foreach \p/\q in {0/1,1/0,4/5,5/4}
    \node[hdcell,fill=hdps] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
  \foreach \p/\q in {0/3,3/0,1/4,4/1,2/5,5/2}
    \node[hdcell,fill=hdsigned] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
  \foreach \p/\q in {1/2,2/1,2/3,3/2,3/4,4/3}
    \node[hdcell,fill=hdcombined] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
  \foreach \p/\q in {0/2,2/0,1/3,3/1,2/4,4/2,3/5,5/3}
    \node[hdcell,fill=hdalbanese] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
  \foreach \p/\q in {1/1,2/2,3/3,4/4}
    \node[hdcell,fill=hdabuaf] at ({\q-\p},{\p+\q-5}) {$h^{\p,\q}$};
\end{tikzpicture}

\vspace{.4em}
\footnotesize
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\hdlegend{hdconstant} & standard &
\hdlegend{hdhkr} & HKR and symmetries \\
\hdlegend{hdps} & Popa--Schnell and symmetries &
\hdlegend{hdsigned} & signed diagonal and HKR \\
\hdlegend{hdcombined} & HKR, signed diagonal, and Popa--Schnell &
\hdlegend{hdalbanese} & \shortstack[l]{Albanese reduction if\\$\dim a_X(X)\geq3$} \\
& & \hdlegend{hdabuaf} & Abuaf if $K_X\simeq\cO_X$
\end{tabular}
\caption{Derived-invariance status of the Hodge numbers of a smooth
projective complex fivefold.  Hodge symmetry and Serre duality are included
in each label.  The yellow cells form the structure-sheaf family and are
settled under the stated Albanese hypothesis (or by Abuaf when $K_X$ is
trivial); the pink interior family is known under Abuaf's hypothesis.  Both
families remain open without additional hypotheses.}
\label{fig:hodge-diamond}
\end{figure}

\section{Ordinary and signed Hochschild diagonals}

Let $X$ be a smooth projective complex $n$-fold and put
\[
 V_k(X)=\bigoplus_{p-q=k}H^q(X,\Omega_X^p).
\]
HKR identifies $V_k(X)$ with $\HH_k(X)$.  Thus a Fourier--Mukai
equivalence preserves
\[
 b_k(X)=\dim V_k(X)=\sum_{p-q=k}h^{p,q}(X).
 \tag{2.1}
\]
The generalized Mukai pairing supplies a parity refinement.

\begin{theorem}[Signed-diagonal theorem]\label{thm:signed}
If $X$ and $Y$ are Fourier--Mukai equivalent smooth projective complex
varieties, then for every integer $k$,
\[
 \boxed{
 s_k(X):=\sum_{p-q=k}(-1)^qh^{p,q}(X)=s_k(Y).}
 \tag{2.2}
\]
Consequently the even-$q$ and odd-$q$ totals on each diagonal are separately
derived invariants.
\end{theorem}

This is numerical information: it does not give canonical isomorphisms of
the individual Hodge spaces.

\section{The Hermitian form}

For $\alpha=\sum_j\alpha_j\in H^*(X,\C)$ set
$\alpha^\vee=\sum_j i^j\alpha_j$.  Under the modified HKR map, the
cohomological Mukai pairing is
\[
 P_X(\alpha,\beta)
 =\int_Xe^{c_1(X)/2}\alpha^\vee\beta.
 \tag{3.1}
\]
Cohomological Fourier--Mukai transforms preserve every $V_k$, are defined
over $\Q$, and are isometries for this pairing
\cite{Caldararu2005,Huybrechts2006}.

Symmetrize with the dimension-dependent sign:
\[
 S_X(\alpha,\beta)=P_X(\alpha,\beta)+(-1)^nP_X(\beta,\alpha).
\]
A graded-commutativity calculation gives
\[
 S_X(\alpha,\beta)
 =2\int_X\cosh\!\left(\frac{c_1(X)}2\right)\alpha^\vee\beta.
 \tag{3.2}
\]
Multiplication by
$\sqrt{\cosh(c_1(X)/2)}$ is a rational congruence, preserving every $V_k$,
from this form to
\[
 Q_X(\alpha,\beta)=\int_X\alpha^\vee\beta.
 \tag{3.3}
\]

Complex conjugation exchanges $V_k$ and $V_{-k}$.  On $V_k$ define
\[
 \mathcal H_{X,k}(\alpha,\beta)=
 \begin{cases}
 Q_X(\alpha,\overline\beta),&n+k\text{ even},\\
 iQ_X(\alpha,\overline\beta),&n+k\text{ odd}.
 \end{cases}
 \tag{3.4}
\]
This is Hermitian.  Rationality makes a Fourier--Mukai transform commute with
conjugation, so the isometry class, and in particular the signature, of
$\mathcal H_{X,k}$ is derived invariant.

\section{Lefschetz-string calculation}

Choose an ample class $L$.  A primitive class $u$ of type $(a,b)$ and total
degree $r=a+b$ generates the string
\[
 u,Lu,\ldots,L^{n-r}u.
\]
Put $\ell=n-r$.  Its contribution to the signed diagonal is
\[
 \sum_{j=0}^{\ell}(-1)^{b+j}
 =\begin{cases}
 0,&\ell\text{ odd},\\
 (-1)^b,&\ell\text{ even}.
 \end{cases}
 \tag{4.1}
\]
The Hermitian form pairs the $j$th and $(\ell-j)$th members.  If $\ell$ is
odd, the entire string is hyperbolic.  If $\ell=2t$, all noncentral terms are
hyperbolic and only $L^tu$ contributes.  The Hodge--Riemann bilinear
relations compute its sign.  Summing the primitive strings gives
\[
 \boxed{
 \sig(\mathcal H_{X,k})=(-1)^{n(n-1)/2}s_k(X).}
 \tag{4.2}
\]
This proves Theorem~\ref{thm:signed}.  When $n+k$ is odd, both sides vanish:
there is no central member in any relevant Lefschetz string.

\section{What parity separation determines}

On a diagonal at depth $r$ from the edge, write
\[
 k=-n+r,\qquad x_j=h^{j,n-r+j}\quad(0\leq j\leq r).
\]
Hodge symmetry and Serre duality give $x_j=x_{r-j}$.  The two invariants are
\[
 b_{-n+r}=\sum_{j=0}^r x_j,
 \qquad
 s_{-n+r}=(-1)^{n-r}\sum_{j=0}^r(-1)^jx_j.
 \tag{5.1}
\]
For $r=2$ they separate the two symmetry orbits.  In all dimensions this
proves derived invariance of
\[
 h^{0,n-2}\quad\text{and}\quad h^{1,n-1}.
 \tag{5.2}
\]
At depth three, however, only
$h^{0,n-3}+h^{1,n-2}$ is forced.  This is the first general edge ambiguity.

\section{The exact fivefold remainder}

For $n=5$, the diagonal $k=-3$ is
\[
 V_{-3}=H^{0,3}\oplus H^{1,4}\oplus H^{2,5}.
\]
Hodge and Serre symmetry give
\[
 b_{-3}=2h^{0,3}+h^{1,4},
 \qquad
 s_{-3}=-2h^{0,3}+h^{1,4}.
\]
Therefore
\[
 \boxed{h^{0,3}=\frac{b_{-3}-s_{-3}}4},
 \qquad
 \boxed{h^{1,4}=\frac{b_{-3}+s_{-3}}2}.
 \tag{6.1}
\]
Together with derived invariance of $h^{0,1}$
\cite{PopaSchnell2011}, this determines $h^{0,q}$ for
$q=0,1,3,4,5$.  The structure-sheaf problem is reduced to
\[
 h^{0,2}(X)\stackrel{?}=h^{0,2}(Y),
 \tag{6.2}
\]
equivalently to invariance of $\chi(\cO_X)$.

For the full Hodge diamond, the ordinary and signed diagonals together with
the two symmetries leave exactly two parameters.  If
$\delta^{p,q}=h^{p,q}(X)-h^{p,q}(Y)$, they may be chosen as
\[
 \delta^{0,2}=a,\quad \delta^{1,3}=-a,
 \qquad
 \delta^{1,1}=c,\quad \delta^{2,2}=-c,
 \tag{6.3}\label{eq:fivefold-defects}
\]
with the remaining nonzero entries forced by Hodge and Serre symmetry.  The
parameter $a$ is the structure-sheaf obstruction; $c$ is an independent
interior obstruction.

\section{Albanese reductions}\label{sec:albanese}

Let $a_X:X\to\operatorname{Alb}(X)$ be the Albanese map of a smooth
projective complex fivefold and set
\[
 c(X)=5-\dim a_X(X).
 \tag{7.1}
\]
This notation is unrelated to the interior parameter $c$ in
\eqref{eq:fivefold-defects}.  Recall that an equivalence is
\emph{Rouquier-stable} if its Rouquier isomorphism carries
$\{\mathrm{id}_X\}\times\operatorname{Pic}^0(X)$ onto
$\{\mathrm{id}_Y\}\times\operatorname{Pic}^0(Y)$.

The cases of small Albanese fiber dimension combine as follows.  If
$c(X)=0$, Caucci--Pareschi prove invariance of every $h^{0,q}$
\cite{CaucciPareschi2019}.  If the equivalence is Rouquier-stable and
$c(X)=1$, Mammola proves that $X$ and $Y$ are birational, so their
$h^{0,q}$ agree.  If it is Rouquier-stable and $c(X)=2$, Mammola proves
\[
 \chi(K_X)=\chi(K_Y).
 \tag{7.2}
\]
Since $\chi(K_X)=-\chi(\cO_X)$ for a fivefold, this kills the sole remaining
structure-sheaf ambiguity $h^{0,2}$ \cite[Theorems~3.15--3.16]{Mammola2023}.

It remains to remove the Rouquier-stability qualification.  In the
non-stable case, the off-diagonal projections of the Rouquier isomorphism
give positive-dimensional abelian varieties in both connected automorphism
groups.  Popa--Schnell's structure theorem exhibits both varieties as
\'etale-locally trivial fibrations over positive-dimensional abelian
varieties, and hence
\[
 \chi(\cO_X)=\chi(\cO_Y)=0
 \tag{7.3}
\]
\cite[Theorem~A(2)]{PopaSchnell2011}.  The stable and non-stable cases
therefore give the unconditional conclusion
\begin{theorem}[Albanese-image reduction]\label{thm:albanese-reduction}
If $X$ and $Y$ are derived-equivalent smooth projective complex fivefolds and
$\dim a_X(X)\geq3$, then
\[
 \boxed{h^{0,q}(X)=h^{0,q}(Y)\quad\text{for every }q.}
 \tag{7.4}
\]
\end{theorem}
Equivalently, the parameter $a$ in \eqref{eq:fivefold-defects} vanishes;
the interior parameter $c$ need not be determined by this argument.

The first residual case is $\dim a_X(X)=2$, or $c(X)=3$.  The Leray
decomposition gives
\[
 \chi(K_X)=\sum_{p=0}^3(-1)^p
 \chi\bigl(R^pa_{X*}K_X\bigr).
 \tag{7.5}
\]
Under Rouquier stability, existing relative-canonical results control the
$p=0,1,3$ terms; the sole defect is
$\chi(R^2a_{X*}K_X)$ \cite{Mammola2023}.  Factoring the Albanese map through
a smooth model of its image, $X\xrightarrow{f}Z\to\operatorname{Alb}(X)$,
relative duality over the smooth locus identifies
\[
 R^2f_*K_X\simeq (R^1f_*\cO_X)^\vee\otimes K_Z.
 \tag{7.6}
\]
Thus the defect is the weight-one relative Picard/Hodge bundle.  If the
general Albanese threefold fiber $F$ has $h^1(F,\cO_F)=0$, this sheaf
vanishes; the corresponding conclusion on the Fourier--Mukai partner and
the non-stable case then give invariance of $h^{0,2}$.  Consequently, any
counterexample over an Albanese surface must have irregular threefold
fibers.

When $\dim a_X(X)=1$, the residual defect involves both
$R^1f_*\cO_X$ and $R^2f_*\cO_X$; vanishing of both on the general Albanese
fourfold fiber again forces invariance of $h^{0,2}$.  When the Albanese image
is a point, this method supplies no additional constraint.

\contributorheading

\standarddisclosure\ The comparison with Roland Abuaf's fivefold theorem is
included explicitly; the signed-diagonal argument is presented independently.

\bibliographystyle{plainnat}
\bibliography{mathlake}
\end{document}

%% file: mathlake-preamble.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\setlist[itemize]{leftmargin=1.45em,itemsep=0.2em,topsep=0.35em}
\setlist[enumerate]{leftmargin=1.7em,itemsep=0.2em,topsep=0.35em}
\newcommand{\HH}{\operatorname{HH}}

\newcommand{\sig}{\operatorname{sig}}

\newcommand{\Q}{\mathbf Q}

\newcommand{\C}{\mathbf C}

\newcommand{\cO}{\mathcal O}

\definecolor{hdconstant}{HTML}{E5E7EB}
\definecolor{hdhkr}{HTML}{B9DDF2}
\definecolor{hdps}{HTML}{B8E3D0}
\definecolor{hdsigned}{HTML}{F6D6A8}
\definecolor{hdcombined}{HTML}{D8C7F0}
\definecolor{hdalbanese}{HTML}{FFF0A8}
\definecolor{hdabuaf}{HTML}{F4B6C2}
\newcommand{\hdlegend}[1]{%
  \fcolorbox{black!65}{#1}{\rule{0pt}{1.25ex}\rule{1.25ex}{0pt}}}

\newcommand{\contributorheading}{%
  \section*{Contributors, affiliations, and support}}
\newcommand{\standarddisclosure}{%
  No individual authorship is designated for this working paper. The AI
  system produced the mathematical synthesis and original draft. Benjamin
  Antieau (Northwestern University) selected the problem, supplied the source
  material, and directed revision. Mathematical claims should be independently
  checked before journal submission.}